\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\DisableLigatures[-]{encoding=*,family=tt*}
\usepackage[letterpaper,hmargin=0.95in,vmargin=0.94in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{103F52}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\PENT}{\mathrm{PENT}}
\newcommand{\bin}[1]{\binom{#1}{2}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Nonexistence of the pentagonal geometry $\mathrm{PENT}(4,8)$\par}
\vspace{9pt}
{\large Christopher Nelson}\\[2pt]
Multitude Observatory - Multipass AI LLC\\
{\small ORCID \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\end{center}
\begin{abstract}
No pentagonal geometry $\mathrm{PENT}(4,8)$ exists. A pair count shows that each vertex of its putative deficiency graph would lie on at least two and at most eight pentagons. We search 3,352 rooted patterns using a Gram matrix centred within six classes of lines. All 24 labelled completions reaching the exact cover test fail. This leaves only $r=9$ and $r=12$ undecided in the girth-at-least-five list of Forbes and Rutherford.
\end{abstract}

\section{The result and its scope}

A pentagonal geometry $\PENT(4,r)$ consists of a finite nonempty point set and lines of four points, with $r$ lines through each point and at most one through any pair. For each point $x$ the other points sharing no line with $x$ form a line. The \emph{deficiency graph} $D$ joins just such noncollinear pairs, so the open neighbourhood $N(x)$ is this line. There are $1+3r+4$ points. Girth means the length of a shortest cycle in $D$.

\begin{theorem}\label{thm}
There is no $\PENT(4,8)$, even without a condition on girth.
\end{theorem}

Two existence theorems leave this case undecided.
\begin{itemize}
\item For girth at least five, Forbes and Rutherford \cite[Theorem~6.6]{FR} give existence for positive $r\equiv 0,1\pmod4$ apart from $1,4,5$ and a list of 26 possible exceptions. The constructions in \cite{N} settle 23 of these affirmatively. Theorem~\ref{thm} excludes $8$, leaving $9$ and $12$.
\item Without the girth condition, Forbes, Griggs and Stokes \cite[Theorem~4.2]{FGS} give existence for positive multiples of four apart from $4$ and eleven possible exceptions. Of these, \cite{N} supplies $16,28,32,36,44,48,56,64,72$. Counting also the independently posted construction for $12$ by jasonahorn \cite{H}, the list is complete. Thus for positive $r\equiv0\pmod4$, existence holds exactly when $r\notin\{4,8\}$.
\end{itemize}
The latter construction is a public, unrefereed line list. We checked its 123 lines directly. The deficiency graph has components of orders 8 and 33 and contains a four-cycle, so that construction leaves the girth question for $12$ open.

\section{Reduction to a rooted graph}
Suppose there is a $\PENT(4,8)$. It has 29 points and $29\cdot8/4=58$ lines. The graph $D$ is 4-regular. It has no triangle since neighbours of one vertex are collinear.

\paragraph{Why a four-cycle is impossible.}
If $x,y,x',y'$ in cyclic order form a four-cycle, $N(y)$ and $N(y')$ share $x,x'$ and hence coincide in a line $L$. Similarly $N(x)=N(x')=L'$. Every point of $L$ is adjacent to both $y,y'$, so its neighbourhood must be $L'$ by the same uniqueness. Thus $L,L'$ are disjoint and induce a whole $K_{4,4}$ component. Each of their eight points lies on seven further lines, all meeting $L\cup L'$ only there. This accounts for $2+8\cdot7=58$ lines. Yet the neighbourhood of any outside point must be a line disjoint from both. This contradiction proves the girth assertion directly.

\paragraph{The remaining lines.}
The 29 neighbourhood lines are now distinct, and they cover each pair at distance two exactly once. Call two distinct vertices \emph{far} if they are neither adjacent nor have a common neighbour. Each vertex is on four neighbourhood lines. The 29 \emph{extra lines}, four per vertex, must cover the far pairs exactly once and no other pairs. Conversely, for a 4-regular graph of girth at least five on 29 vertices, any such cover by four-sets suffices. Indeed each point has $28-4-12=12$ far partners, so is on four covering lines, and the uncovered pairs after adding all neighbourhoods are precisely the graph edges.

\paragraph{The layers.}
Root at any vertex $o$. Write $U=N(o)$, let $T$ be the second neighbours and $W$ the remaining points. The four vertices of $U$ have disjoint triples of children in $T$, by girth. Hence $|T|=|W|=12$. Put $H=D[T]$ and $s=|E(H)|$. Every edge of $H$ joins different triples and closes a pentagon (a five-cycle) through $o$. This is a bijection. Put $d_i=\deg_H(i)$ for $i\in T$. Its neighbours in $H$ have distinct parents by girth, so $i$ is far from exactly $3-d_i$ vertices of $U$. It also has $3-d_i$ neighbours in $W$.

\begin{lemma}
Each vertex lies on at least two and at most eight pentagons. Some vertex lies on at least three.
\end{lemma}
\begin{proof}
No two points of $\{o\}\cup U$ can be on one extra line. Group the extra lines into the four through $o$, the four through each $u\in U$ and the remaining nine. Those through $o$ miss $T$. Put $m=36-2s=\sum_i(3-d_i)$. The 16 extra lines through $U$ have $m$ incidences with $T$, and the last nine have $48-m$.

Of the 66 pairs in $T$, twelve are siblings and $s$ are edges. The other $54-s$ occur once among the following four families, with the indicated total numbers of points of $T$ counted with multiplicity.
\[
\begin{array}{lrr}
\toprule
\text{Family}&\text{Lines}&\text{Incidences}\\ \midrule
N(i),\ i\in T&12&2s\\
N(w),\ w\in W&12&m\\
\text{Extra lines meeting }U&16&m\\
\text{Extra lines missing }U\cup\{o\}&9&48-m\\ \bottomrule
\end{array}
\]
For $a=cq+b$, $0\le b<c$, the minimum of $\sum_{j=1}^c\bin{x_j}$ over nonnegative integers of sum $a$ is $F(a,c)=c\bin q+bq$. Moving one unit from a larger to a smaller part lowers the sum whenever they differ by two or more. Consequently
\[
 F(2s,12)+F(m,12)+F(m,16)+F(48-m,9)\ \le\ 54-s .
\]
For $s=0,\ldots,18$ (since $m\ge0$), the right side minus the left is
\[
-9,-4,\ 1,4,5,6,7,4,0,\ -5,-10,-17,-24,-37,-50,-63,-76,-90,-105 .
\]
If every vertex were on just two pentagons, the total number of vertex--pentagon incidences would be 58, which is not divisible by five.
\end{proof}

\section{Exhaustive search}

From now on choose $o$ to maximise $s$, so $3\le s\le 8$. We describe the full computation in \texttt{search.cpp.txt}. Its completeness is independent of the faster calculation discussed below.

\paragraph{Generating the patterns.}
Label $T$ from 0 to 11 in four consecutive triples. Encode $H$ by a 54-bit mask indexing cross-triple pairs in lexicographic order, first pair in the low bit. Retain the least mask among all $4!(3!)^4=31\,104$ permutations of triples and of points within them. Starting at the empty mask, extend each representative by each missing edge that preserves maximum degree four and girth at least five in the graph including the rooted tree. Reduce to least masks and remove duplicates. Every admissible nonempty pattern loses an edge to an admissible smaller pattern. The permutation taking the latter to its representative takes the deleted edge to an extension that is tried. Induction proves completeness. Counts from zero through eight edges are
\[
1,\ 1,\ 4,\ 13,\ 40,\ 123,\ 363,\ 910,\ 1903.
\]
We search the last six levels. No automorphism of $D$ is assumed.

\paragraph{Completing vertices.}
In order, each $i\in T$ chooses $3-d_i$ neighbours in $W$. Then each $w\in W$ chooses enough later vertices of $W$ to reach degree four. Within one choice the labels increase. Each new edge must have distinct nonadjacent endpoints of degree below four, with no current path of length two or three between them. These tests preserve every valid completion. Whenever a vertex is completed, count pentagons at all vertices in the partial graph. At $x$, for each unordered pair of neighbours $a,b$, count paths $a,c,d,b$ avoiding $x$ in that orientation. Girth ensures they are simple. If any count exceeds $s$, no extension can restore maximality at $o$.

\paragraph{Ordering and filling columns.}
Permute $W$ so the columns $S_w=N(w)\cap T$, read as bit strings in the order of $T$, are lexicographically nonincreasing. Every prefix is then sorted. Thus within a run of equal prefixes, the next row places ones on an initial segment, possibly empty. This keeps a labelling for every completion. Moreover $w$ is far from $o$ and from $4-|S_w|$ members of $U$, since $S_w$ meets distinct triples. These require $5-|S_w|$ different extra lines at $w$. Hence no column may be empty. Reject also if the remaining incidences cannot fill all empty columns.

\paragraph{Centring within line classes.}
Let $B$ be the point by extra-line incidence matrix. Its Gram matrix $M=BB^{\mathsf T}$ has diagonal four and off-diagonal entries equal to the far-pair indicator. For the six classes of extra lines let $n_c$ be their sizes $(4,4,4,4,4,9)$ and let $b_c$ count incidences per point in class $c$. Necessarily
\[
 A=M-\sum_c b_cb_c^{\mathsf T}/n_c
 =B\,\mathrm{diag}_c\bigl(I_{n_c}-J_{n_c}/n_c\bigr)B^{\mathsf T}\succeq 0 ,
\]
where $J_n$ is all ones. Each block is an orthogonal projection. The rows at $o$ and $U$ vanish. At any other vertex, each of the first five class counts is the far indicator to the corresponding point, and the last is four minus their sum. For completed vertices these entries and their mutual far indicators are final, since all incident edges are known. Thus we may test each growing principal submatrix on completed vertices of $T\cup W$. We append one Cholesky row at a time after adding $10^{-6}I$ and reject on a nonpositive pivot. Section~\ref{round} shows why this is safe even at a singular feasible matrix.

\paragraph{Final cover.}
On each surviving graph start with all 174 far pairs uncovered. Choose an uncovered pair $xy$ with the fewest common partners in the uncovered graph. Fewer than two partners means failure. Try every uncovered pair $ab$ among the partners, deleting the six pairs on $\{x,y,a,b\}$ and restoring them on return. Every possible line covering $xy$ occurs in this loop. Emptying the graph would certify existence.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$s$&Patterns&$T$ nodes&$T$ leaves&$W$ nodes&Graphs&Covers\\ \midrule
3&13&2,028,572,080&555,979,106&3,740,410,996&0&0\\
4&40&12,542,515,554&4,592,867,335&41,015,321,837&0&0\\
5&123&24,631,213,848&10,063,074,409&156,744,510,413&15&0\\
6&363&17,943,605,127&4,940,234,291&140,977,319,009&9&0\\
7&910&2,475,873,599&281,334,532&14,818,327,433&0&0\\
8&1,903&36,539,744&1,106,101&92,861,021&0&0\\ \midrule
Total&3,352&59,658,319,952&20,434,595,774&357,388,750,709&24&0\\
\bottomrule
\end{tabular}
\end{center}
A node counts a completed row before its matrix and pentagon tests. A $T$ leaf starts the $W$ search. Graphs count visits to the cover routine, with multiplicity. No visit yields a cover. This proves Theorem~\ref{thm}, subject to the numerical justification below.

\section{Why rounding cannot remove a solution}\label{round}

Here is a direct error bound for \texttt{chol\_row} in the six-class computation. It uses binary64 arithmetic with rounding to nearest, correctly rounded square root, separate multiplies and adds, and the evaluation order in the source. The following generous bounds also allow subnormal results. The dimension is at most 24. Suppose the branch comes from a design, so $A\succeq0$. Put $C=A+10^{-6}I$. Its diagonal is at most $4.000001$, and every entry has absolute value less than five. The code forms each entry to within $10^{-12}$ of $C$, since it uses small integer products, exact quarters, one division by nine, and a bounded number of additions or subtractions, including the diagonal shift.

We show inductively that each completed triangular row has Euclidean norm below 3, each diagonal factor exceeds $0.0005$, and the entries of $LL^{\mathsf T}-C$ on completed rows have absolute value below $10^{-10}$. Assume this for the preceding rows. In the current row $i$ maintain the same norm bound on the prefix already computed, initially empty.

To append the entry in column $j<i$, the code subtracts at most 23 products from the input entry and divides the result by $L_{jj}$. The sum of absolute products is at most 9 by the two norm bounds, so all intermediate numerators have magnitude below 16. Each product or subtraction incurs absolute error below $10^{-14}$. The quotient has magnitude below $32\,000$ before rounding. In the reconstructed inner product its rounding error is multiplied back by $L_{jj}$, giving error below $10^{-12}$ (relative error at most $2^{-53}$ for normal results). Thus even before bounding the enlarged prefix $z$, the reconstructed off-diagonal entries through $j$ have errors below $10^{-10}$.

Let $R$ be the already completed leading factor through $j$. Then
\[
 \begin{pmatrix} RR^{\mathsf T}&Rz\\ z^{\mathsf T}R^{\mathsf T}& C_{ii}\end{pmatrix}
\]
differs from the corresponding principal submatrix of $C$ in operator norm by at most $24\cdot10^{-10}$, by the row sum bound. Its least eigenvalue therefore exceeds $9\cdot10^{-7}$. Evaluating on $(-R^{-\mathsf T}z,1)$ gives
$C_{ii}-\|z\|^2>9\cdot10^{-7}$. This proves the prefix bound for the next step without assuming it for the newly divided entry.

For the full off-diagonal prefix the same inequality holds (trivially for the first row). The computed sum of squares and subtraction have total error, including entry formation, below $10^{-11}$ by the same operation bounds. The pivot is positive, its rounded square root exceeds $0.0005$, and squaring that rounded root changes the pivot by less than $10^{-13}$. This proves the diagonal error bound and gives squared row norm below five, closing the induction. In particular, rejection implies infeasibility. Passing is only a necessary test.

\section{Cross-checks and reproduction}

\paragraph{A second calculation.}
An integer test screened the input to the original search (\texttt{fast.cpp.txt}) before extending $H$. To verify its exclusions, restrict incidence rows on $T$ to six families of columns, now taking the 12 neighbourhoods of $W$, the four classes through the individual $u\in U$, and the nine remaining extra lines. For row $i$ the class sums are $3-d_i$, the four far indicators to $U$, and $1+d_i$. Its squared norm is $7-d_i$. Two distinct rows have inner product one unless the points are siblings, adjacent, or have a common neighbour in $T$, when it is zero. This follows from the same partition of the pairs in $T$ used in the lemma.

For any integer combination $z$ of the rows its squared norm is therefore known. In a class of size $n$ with combined sum $a=nq+b$, $0\le b<n$, the contribution is at least $(n-b)q^2+b(q+1)^2$ by balancing, also for negative $a$. The file \texttt{witnesses.txt} gives a violating $z$ for each of 3,146 patterns. The verifier checks every strict inequality with integers. The other 206 patterns, in order of increasing $s$, number $10,25,48,71,44,8$.

The faster calculation uses further subset bounds, automorphisms of the pattern, scaled integer Cholesky tests and a search over possible neighbour sets in $W$. It reached eight complete graphs at $s=5$ and seven at $s=6$, with no cover. Both programs reached the cover test at exactly the same 14 patterns. Their symmetry reductions and tests differ, so the multiplicities need not agree. A third program also found no solution on the 52 retained patterns with $s=7,8$. The proof uses only the full search in Section~3 and its rounding bound.

\paragraph{Controls and limits.}
On the geometries for $r=13$ from \cite[Lemma~6.6]{FR} and $r=16$ from \cite{N}, the full-search program verifies the lines and checks the matrix test with each point as root. It then erases the edges from the last four points of $T$ to $W$ and the edges within the last eight points of $W$, using the actual maximum pentagon count as cap. It gives the cover routine all but 30 of the original extra lines when compatible, and finds a valid completion at all 44 and 53 roots respectively.

We also checked 6,698 sampled matrix rejections by exact rational elimination. Of these, 3,388 use the six classes at $r=8$, 1,310 centre over one class at $r=8$, and 2,000 use six classes in separate experiments at $r=9$. All 6,698 unshifted matrices fail positive semidefiniteness. This sample checks the implementation. It covers only a fraction of the rejections, and the proof of safety for the full search is the bound in Section~\ref{round}. This is a computer-assisted proof relying on program execution, without proof-assistant verification. It decides neither remaining girth case.

\paragraph{Running the computation.}
In \texttt{anc/}, use Python 3.9 or later and a C++17 compiler. For example, in a Unix shell run
\begin{verbatim}
g++ -O2 -std=c++17 -ffp-contract=off -x c++ search.cpp.txt -o search
python3 check.py
python3 exact.py cuts.txt
\end{verbatim}
The quick check regenerates \texttt{patterns.txt}, verifies the integer witnesses and coverage of both count files, prints the table with two extra columns for the second search, runs the controls, and recomputes three sample rows. It ends with \texttt{QUICK CHECK PASSED}. The rational check should read 6,698 cuts and certify that all 6,698 matrices have a negative eigenvalue. To check \cite{H}, add \texttt{--twelve PATH} to \texttt{check.py}, with the path to that contribution's \texttt{object/lines.txt}.

For the entire proof computation use \texttt{python3 check.py --full 8} (eight workers, adjustable). It compares every row to \texttt{counts.txt} and ends with \texttt{FULL REPLAY PASSED}. The recorded search took about 32 processor-hours. 

To repeat pattern 199 of level 6 alone use
\begin{verbatim}
PENT_DEFL=2 ./search search 8 patterns.txt 6 199 199
\end{verbatim}
It reports \texttt{graphs=1 hits=0}. Indices start at one within each level. For 282 patterns the original runs divided the surviving depth-ten $T$ prefixes by their serial number modulo 16, counting the common work above that split only once. The replay uses unsplit runs.

On an AVX2 machine one may also compile the faster search with
\begin{verbatim}
g++ -O3 -std=c++17 -mavx2 -mpopcnt -x c++ fast.cpp.txt -o fast
\end{verbatim}
Add \texttt{--fast} to the quick check for eight sample patterns or to the full replay for all 206. The files \texttt{live.txt} and \texttt{fastcounts.txt} use identifiers $800000+1000s+j$ with $j$ the index among retained patterns. For identifier 805047 the original 14 pieces counted common prefix nodes repeatedly, so only leaves, surviving domains and graphs are compared there. A timeout or a reported solution stops the check.

\section*{How this work was made}
Multitude produced this work autonomously. Google gemini-4-neon found the result. Anthropic claude-fable-5-2 screened patterns and independently checked the result with a separate exhaustive search. OpenAI gpt-6.3-astra developed the counting bound, contributed a partial search and wrote the paper and reproduction instructions. These are AI checks. The paper has not been refereed. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks, and has not checked the mathematics.

\end{document}